%% file: main.tex
\documentclass[11pt]{article}
\newcommand{\papertitle}{Recovering weighted Pl\"ucker participation from scores and pair probabilities}
\newcommand{\runningtitle}{Weighted Pl\"ucker participation \enspace / \enspace Recovery}
\newcommand{\printedtitle}{Recovering weighted Pl\"ucker participation\\from scores and pair probabilities}
\input{style}
\begin{document}
\paperbegin

\begin{abstract}
An observer of a weighted rank-two Grassmannian can vary one conductance
or measure pairs of labels at the maximizing plane. What do these observations
determine? For four labels the full marked basis polynomial misses exactly
one symmetric invariant. For five labels, two scores at arbitrary distinct
positive marks recover the four unmarked conductances up to permutation.
At a single weighting the tilted law and the squared-minor law have identical
one-label marginals. Their readings on any one pair determine the deficit
for four labels. For five labels even two pairs can fail. Recovery holds
uniformly precisely for disjoint, noncrossing pairs. We give a formula in
the two successful cases and exact ambiguities in the other five.
\end{abstract}

\section{Two observation problems}\label{sec:model}
Let $n=4$ or $5$. Place the labels in order around a circle. Give label $i$
a positive conductance $r_i$ and put $v_{ij}=r_i r_j$, $x_{ij}=\sqrt{v_{ij}}$.
For a plane in the ordinary closure of the positive top cell
$\Gr_{>0}(2,n)$, let $p$ be its nonnegative unit Pl\"ucker vector.
Equivalently, $p_{ij}$ are the ordered two-by-two minors of a suitably
oriented orthonormal frame. Define
\[
 Z=\sum_{i<j}v_{ij},\qquad F=\max_p\ip{x}{p}^{\,2},\qquad D=\log(Z/F).
\]
The squared height $F$ measures how well a plane can align with $x$.
Cauchy--Schwarz gives $F\le Z$. Equality would require $p=x/\sqrt Z$.
On any four labels the three complementary products of $x$ are equal and
positive, so their alternating sum cannot vanish. Thus $D>0$.
In ranks one and corank one every such positive vector is realizable.
Four labels give the first obstruction. At unit weights the comparison is $F=3+2\sqrt2$ against $Z=6$.

\begin{description}[style=nextline,font=\sffamily\bfseries]
\item[Marked measurements.]
An observer knows the polynomial $Z(t)$ with $r_n=t$ and may choose
positive marks at which to observe $F(t)$. The target is the unordered
list of the other conductances, including multiplicities.
\item[Pair measurements.]
All conductances are fixed and unknown. The observer knows the single
number $Z$ and, on designated pairs $e$, the two probabilities
\[
 T_e=x_e p_e/\sqrt F,\qquad Q_e=p_e^2
\]
at the maximizing plane. The target is $D$, or equivalently $F$.
\end{description}
Both laws sum to one. The cyclic order matters for pair measurements
even though the maximum itself is symmetric in all conductances.

The unweighted extremal problem and the weighted characteristic polynomial
are treated in \cite{cyclic,boundary}. In these two small dimensions a
single quadratic suffices. We derive it and its entrywise derivative below
to keep the inverse arguments independent of any general positivity result.
The height $\ip xp$ is linear in the Pl\"ucker vector, and for every choice of
conductances it has one maximizing plane. The contrast is with likelihoods.
Friedman \cite{Friedman} treats the positive Grassmannian of lines as a
statistical model and shows that a log-likelihood on four labels can have
two local maxima.

Related identifiability questions start from more data and ask for more.
The squared minors $p_I^2$ are the law of a projection determinantal point
process. Hino and Yano \cite{HinoYano} give examples of kernel
transformations that preserve the full law of a $k$-determinantal process.
Villacis
\cite[Theorem 1.1]{Villacis} shows that all principal minors of an orthogonal
projection determine the coordinatewise absolute values of the vectors in its
image. Here only one or two pair probabilities are seen, in two laws at a
maximizing plane, and the target is the single number $D$.

Sections~\ref{sec:marked} and \ref{sec:four} treat marked data and
four-label pairs. Sections~\ref{sec:single} and \ref{sec:two}
treat five-label pairs.

\section{The spectrum and the observed probabilities}\label{sec:spectrum}
Let $H$ be the fourth elementary symmetric sum of \emph{all} the conductances.
For an observed chord $e=ij$ define
\[
 B_e=\sum_{\substack{k<l\\k,l\notin e}}\epsilon(e,kl)\, r_k r_l,
 \qquad \epsilon(e,kl)=
 \begin{cases}-1 &\text{if the chords cross},\\
                1 &\text{otherwise}.\end{cases}
\]
The sign comes from the middle term in a four-index Pfaffian.

\begin{lemma}[Score and optimizing plane]\label{lem:plane}
Write $\Delta=\sqrt{Z^2-4H}$. Then $\Delta>0$ and the unique maximizing
plane on the closure is in the positive top cell. Its score and minors are
\begin{equation}\label{eq:spectral}
 F=\frac{Z+\Delta}{2},\qquad
 p_e=\frac{x_e(F-B_e)}{\sqrt F\,\Delta}.
\end{equation}
The pair probabilities are equivalent to the two readings
\begin{equation}\label{eq:readings}
 u_e=\frac{T_e^2}{Q_e}=\frac{v_e}{F},\qquad
 R_e=\frac{Q_e}{T_e}=\frac{F-B_e}{\Delta}.
\end{equation}
\end{lemma}
\begin{proof}
Let $A_{ij}=\sqrt{r_i r_j}\,\operatorname{sgn}(j-i)$. The height of
an oriented orthonormal frame $(u,v)$ is $u^\mathsf{T}Av$. On the
full real Grassmannian the maximum height is the largest singular value.
Indeed $Av\perp v$, so choose a top right singular vector and take
$u=Av/\|Av\|$. By principal minor expansion,
\[
 \det(\lambda I-A)=\lambda^{n-4}(\lambda^4+Z\lambda^2+H).
\]
Odd principal minors vanish. Each four-index Pfaffian equals the square
root of the corresponding fourfold product, since the signs sum to $1$.
The two squared singular values, counted once per pair, are the roots
of $f(z)=z^2-Zz+H$.

Fix $e=ij$, write $w=r_i r_j$, $s=r_i+r_j$, and let $L,M,N$ be the first
three elementary sums on the remaining labels ($N=0$ for $n=4$). Then
\[
 Z=w+sL+M,\qquad H=wM+sN,\qquad f(M)=s(N-LM)<0.
\]
Both roots are positive, and the larger one, $F_*$, exceeds $M\ge B_e$.
Its singular subspace is two-dimensional and invariant under $A$. This
forces a unique maximizing oriented plane.

Vary just the upper entry $x_e$ and its skew mate. For the perturbed
matrix $Z$ and $H$ denote the sums of squared upper entries and squared
four-index Pfaffians, respectively. At the original matrix
$Z'=2x_e$ and $H'=2x_eB_e$, by the Pfaffian signs. The maximum height
$\sqrt{F_*}$ is differentiable by root separation. It touches the linear
height of the fixed maximizing frame from above. The derivatives agree,
so differentiating $f(F_*)=0$ gives
$p_e=x_e(F_*-B_e)/(\sqrt{F_*}\Delta)>0$.
Thus $F=F_*$ on the required domain. Substitution gives
\eqref{eq:readings}, with inverse $T_e=u_eR_e$ and $Q_e=u_eR_e^2$.
\end{proof}

\begin{lemma}[Marginals]\label{lem:marginal}
At the optimizer the two laws have the same inclusion probability for
each label.
\end{lemma}
\begin{proof}
Multiply column $i$ by $e^s$ and renormalize the wedge. Both signs of
$s$ are feasible. The derivative of log height at zero is
$\sum_{e\ni i}(T_e-Q_e)$, hence vanishes by optimality.
\end{proof}

These identities give an interpretation of both laws. For the normalized
basis law $\mathsf P_e=v_e/Z$, one has
\[
 D=\min_{p\in\overline{\Gr_{>0}(2,n)}}\left(-2\log
       \sum_e\sqrt{\mathsf P_e\,p_e^2}\right).
\]
At the optimum the summands, divided by their sum, give $T_e$.
Since \eqref{eq:spectral} is smooth, touching the maximum with the
fixed optimizing plane gives
\[
 \partial_{\log r_i}\log F=\sum_{e\ni i}T_e
    =\sum_{e\ni i}Q_e,\qquad
 \partial_{\log r_i}D=\sum_{e\ni i}(\mathsf P_e-T_e).
\]
The first equality comes from varying the weight. Lemma~\ref{lem:marginal}
uses a separate variation of the plane to obtain the second.

\section{A marked conductance}\label{sec:marked}
Write $e_j$ for the elementary sums of the \emph{unmarked} conductances,
with $e_j=0$ above their number. The known polynomial gives $e_1,e_2$.
The missing information appears in a second affine function,
\begin{equation}\label{eq:second}
 Z(t)=e_2+t e_1,\qquad Y(t)=F(t)(Z(t)-F(t))=e_4+t e_3 .
\end{equation}

\begin{theorem}[Exact scores at positive marks]\label{thm:marked}
For $n=4$, the product $abc$ is a complete additional invariant at fixed
$Z(t)$. For $n=5$, two scores at any distinct positive marks suffice to
recover the unordered unmarked conductances. Two are necessary in the
worst case for each feasible $Z(t)$ that admits unequal unmarked
conductances. An all-equal unmarked list is forced by $Z(t)$ alone.
\end{theorem}
\begin{proof}
For the triple $a,b,c$ the formula is
\[
 F(t)=\frac{Z(t)+\sqrt{Z(t)^2-4abc\,t}}2,\qquad
 abc=\frac{Y(t)}t .
\]
At fixed $Z$ any sufficient extra data must therefore distinguish different
products, and equal products give identical scores at every mark. The
three conductances are the roots of $u^3-e_1u^2+e_2u-abc$.

For four unmarked conductances, put $Y_j=Y(t_j)$. Equation~\eqref{eq:second}
gives
\[
 e_3=\frac{Y_2-Y_1}{t_2-t_1},\qquad
 e_4=\frac{t_2Y_1-t_1Y_2}{t_2-t_1}.
\]
The desired multiset consists of the roots of
$q(u)=u^4-e_1u^3+e_2u^2-e_3u+e_4$. No ordering is visible in these data.

For any chosen $t_0>0$, replacing $q(u)$ by $q(u)-\eta(u+t_0)$ leaves $e_1,e_2$ unchanged. It raises $e_3$ by $\eta$ and lowers $e_4$ by $\eta t_0$. Hence it preserves both $Z$ and $Y(t_0)$, and therefore the larger root $F(t_0)$.

For an explicit example take $q=(u-1)(u-2)(u-3)(u-4)$ and $\eta=1/[4(t_0+5)]$. At the five half-integers from $1/2$ to $9/2$ the signs of $q$ alternate and $|q|\ge9/16$. The perturbation has magnitude less than $1/4$ there. Thus the perturbed quartic has one positive root in each successive interval. Both quadruples have $Z(t)=35+10t$ regardless of how $t_0$ is selected, and they differ since their products differ. This also gives a zero-measurement ambiguity.

For any feasible $e_1,e_2$ the squared distance from the equal quadruple is
\[
 \sum_{i=1}^4(r_i-e_1/4)^2=\tfrac34e_1^2-2e_2.
\]
At zero radius the answer is forced. At positive radius the feasible quadruples form a nonempty relatively open part of a two-sphere in the sum hyperplane. The six equal-coordinate planes cut out only circles, so some feasible quadruple has distinct entries. A sufficiently small nonzero perturbation as above keeps one root near each of the four positive simple roots, by sign changes on disjoint intervals. The zero-radius argument for a triple uses $2e_1^2/3-2e_2$ in place of the displayed expression.
\end{proof}

\parthead{An integer example at a fixed mark}
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccccc@{}}
\toprule
Conductances & $Z(t)$ & $e_3$ & $e_4$ & $Y(1)$ & $Y(2)$\\
\midrule
$(1,5,6,14)$ & $209+26t$ & 604 & 420 & 1024 & 1628\\
$(2,2,9,13)$ & $209+26t$ & 556 & 468 & 1024 & 1580\\
\bottomrule
\end{tabular}
\end{center}
Both give $F(1)=(235+\sqrt{51129})/2$. A second mark separates them. The result concerns exact observations and gives no uniform guarantee for noisy root recovery.

\subsection{A sharp range for a fixed polynomial}\label{sec:range}
\begin{corollary}\label{cor:range}
For $Z(t)=24+9t$, the sum of the three conductances is $9$ and their pair sum is $24$. This leaves exactly one symmetric parameter. At $t=1$ its full effect is
\[
 \boxed{\displaystyle
 \frac{33+\sqrt{1009}}2\ \le F(1)\le\ \frac{33+\sqrt{1025}}2.}
\]
Both endpoints occur with strictly positive conductances. In fact the same triples extremize $F(t)$ for every $t>0$.
The maximum occurs at $(1,4,4)$ and the minimum at $(2,2,5)$, up to
permutation. Every intermediate score occurs.
\end{corollary}
\begin{proof}
Write $P=abc$. Set $u=3+y$ in the cubic for the three conductances. The resulting equation is
\[
 y^3-3y=P-18 .
\]
The left side has a local maximum $2$ at $-1$ and a local minimum $-2$ at $1$. Hence there are three real roots counted with multiplicity exactly for $16\le P\le20$. All three then lie in $[-2,2]$, since the outer branches increase and the values at $\pm2$ are $\pm2$. Translating back gives positive roots in $[1,5]$. Conversely, their cubic fixes the required sum and pair sum. The score decreases strictly with $P$ since $\partial F/\partial P=-t/\Delta$ at fixed $Z$.
At $P=16$ the cubic factors as $(u-1)(u-4)^2$. At $P=20$ it is
$(u-2)^2(u-5)$. This gives the endpoints and all equality cases. Figure~\ref{fig:range} shows the product as a function of one label.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.03in,y=.38in,font=\sffamily\small]
  \fill[mist] (1,0) rectangle (5,4);
  \foreach \val in {0,2,4}{
    \draw[slate!35] (1,\val) -- (5,\val);
    \node[anchor=east,text=slate] at (.96,\val) {\pgfmathparse{int(16+\val)}\pgfmathresult};
  }
  \foreach \b in {1,2,3,4,5}{
    \draw[slate!35] (\b,0)--(\b,4);
    \node[below,text=slate] at (\b,-.1) {\b};
  }
  \draw[sea,very thick,domain=1:5,samples=121,smooth] plot (\x,{(\x-3)^3-3*(\x-3)+2});
  \foreach \b in {1,4}{\fill[sea] (\b,0) circle (2.7pt);}
  \foreach \b in {2,5}{\fill[rust] (\b,4) circle (2.7pt);}
  \node[above,text=sea] at (4,.25) {max $F$};
  \node[below,text=rust] at (2,3.75) {min $F$};
  \node[left,text=ink] at (.58,2) {$P$};
  \node[right,text=ink] at (5.08,0) {$b$};
\end{tikzpicture}

\caption{The second label $b$ determines $P=b(24-9b+b^2)$. Dots mark the two extreme scores.}\label{fig:range}
\end{figure}
Every $b$ on the graph occurs. Indeed $a+c=9-b$ and $ac=24-9b+b^2>0$ give
$(a-c)^2=3(b-1)(5-b)\ge0$ throughout $[1,5]$. Thus $a,c$ are real and positive, possibly equal.
The score gap at $t=1$ is $8/(\sqrt{1025}+\sqrt{1009})$.
Both the additive loss $h=33-F$ and the logarithmic deficit are
largest at $(2,2,5)$.

\section{Four labels and a single observed pair}\label{sec:four}
For $e$ let $\bar e$ be its complementary pair. Write $\eps_e=1$ on
sides and $-1$ on diagonals. Here $B_e=\eps_e v_{\bar e}$ and
$v_e v_{\bar e}=H=Fh$ with $h=Z-F$. In particular,
\[
 p_e=\frac{\sqrt F}{\Delta}
       \left(\sqrt{v_e}-\eps_e\frac{h}{\sqrt{v_e}}\right).
\]

There is also a geometric way to see the product in this expression.
The symmetric involution $(Jy)_e=\eps_e y_{\bar e}$ encodes the
Pl\"ucker relation $\ip{p}{Jp}=0$. Write $y_\pm=(y\pm Jy)/2$.
For $s=\sqrt H$ one has $\ip{x}{Jx}=2s$ and $Z\ge6s$, hence
\[
 \|p_\pm\|^2=\tfrac12,\qquad \|x_\pm\|^2=(Z\pm2s)/2,\qquad
 \ip{x}{p}\le\frac{\sqrt{Z+2s}+\sqrt{Z-2s}}2.
\]
Equality requires $p_\pm=x_\pm/\sqrt{Z\pm2s}$. Adding gives the
displayed optimizer, since $\sqrt{Z\pm2s}=\sqrt F\pm\sqrt h$.
The two orthogonal projections explain why a single product suffices.

\begin{proposition}[Recovery and detection]\label{prop:four}
Every pair distinguishes $T$ from $Q$ for four positive labels. One
scalar computed from the two readings recovers the deficit,
\begin{equation}\label{eq:K}
 K=\frac{T_e(T_e-Q_e)}{Q_e(\eps_e-T_e)}
   =\frac{h}{F},\qquad F=\frac{Z}{1+K},\qquad D=\log(1+K).
\end{equation}
\end{proposition}
\begin{proof}
Substituting the optimizer gives
\[
 T_e=\frac{v_e-\eps_e h}{\Delta},\qquad
 Q_e=\frac{F(v_e-\eps_e h)^2}{\Delta^2 v_e},\qquad
 T_e-Q_e=\frac{h}{\Delta^2}\bigl(\eps_e Z-v_e-v_{\bar e}\bigr).
\]
Thus $T-Q$ is positive on sides and negative on diagonals. Eliminate
$v_e$ from $T_e^2/Q_e=v_e/F$ and $\Delta T_e=v_e-\eps_e h$, using
$\Delta=F-h$. This gives \eqref{eq:K}. Every $Q_e$ is positive and
$0<T_e<1$, so all denominators are nonzero.
\end{proof}

By Lemma~\ref{lem:marginal}, a pair is the smallest inclusion event that
can distinguish the laws. Add the zero incident sums at $i,j$ and subtract
those at the other two labels. This gives twice the difference between
complementary discrepancies. In order $12,13,14,23,24,34$, the vector
$T-Q$ therefore has the form $(d,f,g,g,f,d)$ with $d+f+g=0$.
Two noncomplementary entries specify the full discrepancy.

\subsection{The two endpoints as probability laws}
At $t=1$, use pair order $12,13,14,23,24,34$. The columns below specify the two laws for each vector of conductances. Take $h=(33-\Delta)/2$, $T=L/\Delta$ and $Q=T-hC/\Delta^2$.
\begin{center}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}lcc@{}}
\toprule
$r$ & $(1,4,4,1)$ & $(2,2,5,1)$\\
\midrule
$\Delta$ & $\sqrt{1025}$ & $\sqrt{1009}$\\
$v$ & $(4,4,1,16,4,4)$ & $(4,10,2,10,2,5)$\\
$L$ & $(4-h,4+h,1-h,16-h,4+h,4-h)$ & $(4-h,10+h,2-h,10-h,2+h,5-h)$\\
$C$ & $(25,-41,16,16,-41,25)$ & $(24,-45,21,21,-45,24)$\\
\bottomrule
\end{tabular}
\end{center}
The common inclusion probabilities in label order are
\[
 \frac{(9,24,24,9)-h\mathbf{1}}{\Delta}
 \quad\text{and}\quad
 \frac{(16,16,25,9)-h\mathbf{1}}{\Delta},
\]
using the respective $h,\Delta$. For $13$, the excess $Q_{13}-T_{13}$ is $41h/1025$ and $45h/1009$ respectively. The statistic $K$ equals $(33-\Delta)/(33+\Delta)$ in either case.

\parthead{Why subtracting the readings loses information}
Along the curve in Section~\ref{sec:range}, $g(b)=Q_{13}-T_{13}=(57-8b+b^2)h/\Delta^2$. Its values satisfy $g(4)<g(1)<g(2)$, since the factors are $41,50,45$ respectively, $P(4)=P(1)=16$, and $h(2)/h(1)>20/16$ by $h=P/F$. Some $2<b<4$ therefore gives $g(1)$ with $P>16$. Even total variation fails here, since the two crossing pairs carry all the excess of $Q$ over $T$ and thus $\|Q-T\|_{\rm TV}=2g(b)$.

For the side $12$ use $c$ as the parameter. The discrepancy is
$(9+8c-c^2)h/\Delta^2$. It is smaller at $4$ than at $2$, since the
factors are $25$ and $21$ and $h(2)/h(4)>20/16$. It is larger at $5$
than at $2$ since the products agree and $24>21$. Some $4<c<5$
therefore matches the discrepancy at $2$ with smaller product.
Complementarity and permutation give the same failure on every side.

The common marginal itself can still carry information across different
inputs. On this family $m_4=(9-h)/(33-2h)$ at $t=1$, so
$h=(9-33m_4)/(1-2m_4)$. Thus $m_4$ predicts the score even though it
takes the same value under both laws at a given input.

\section{Five labels and a single observed pair}\label{sec:single}
The two readings in \eqref{eq:readings} survive. What fails is the identity
$v_e B_e=\eps_e Fh$. In the notation of Lemma~\ref{lem:plane}, $H=wM+sN$
has a positive extra term even for a side. For a diagonal the signs
in $B_e$ also change. For example,
\[
 B_{12}=r_3r_4+r_3r_5+r_4r_5,\qquad B_{13}=r_4r_5-r_2(r_4+r_5).
\]
Knowledge of $v_e$ in addition to the probabilities would give $F=v_e/u_e$.
Here the conductances are unknown.

\begin{proposition}[Single-pair ambiguity]\label{prop:one}
For either a side or a diagonal there are fixed data $(Z,T_e,Q_e)$
compatible with an interval of deficits. Two different deficits can even
give the same observations on $12$ and $13$ simultaneously.
\end{proposition}

\subsection{A simultaneous example}\label{sec:example}
Start with the following two ordered vectors. For each row divide all five entries by the square root of its own $Z$. This sets $Z=1$ and preserves $T,Q,D$, since common scaling by $c>0$ multiplies $Z,F$ by $c^2$ and keeps the optimizing plane fixed.
\[
 \begin{aligned}
 A&=\left(\frac13,\frac12,\frac12,\frac14,\frac1{13}\right),\\[3pt]
 B&=\left(\frac12,\frac13,\frac13,\frac{17+2\sqrt{55}}{69},\frac{17-2\sqrt{55}}{69}\right).
 \end{aligned}
\]
Every entry is positive. Before rescaling the last two labels have sum and product $(17/52,1/52)$ and $(34/69,1/69)$, respectively. Direct substitution gives
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Input & $Z$ & $H$ & $F$ & $\Delta$ & $B_{12}$ & $B_{13}$ & $v_{12}=v_{13}$ \\
\midrule
$A$ & $27/26$ & $1/26$ & $1$ & $25/26$ & $19/104$ & $-15/104$ & $1/6$\\
$B$ & $214/207$ & $7/207$ & $1$ & $200/207$ & $37/207$ & $-31/207$ & $1/6$\\
\bottomrule
\end{tabular}
\end{center}
In each row $Z=1+H$ and $H<1$, so the larger root is $1$. The following observations agree exactly, before and after rescaling.
\begin{center}
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}lccc@{}}
\toprule
Pair & $R_e=Q_e/T_e$ & $T_e$ & $Q_e$\\
\midrule
Adjacent $12$ & $17/20$ & $17/120$ & $289/2400$\\
Nonadjacent $13$ & $119/100$ & $119/600$ & $14161/60000$\\
\bottomrule
\end{tabular}
\end{center}
\highlight{$\displaystyle D_A=\log(27/26)\qquad\ne\qquad D_B=\log(214/207).$}
At common $Z=1$, the scores are $26/27$ and $207/214$, differing by $25/5778$. A cyclic relabeling preserves the crossing signs in the formulas and carries each example to any pair of the same type.

\parthead{How to obtain the two rows}
Use $(a,b,b,c,d)$, with $c,d$ specified by their sum $U$ and product
$V$. For any $q\ge13$, take
\[
\begin{array}{c|ccccc}
 & a&b&U&V&H\\ \hline
 A&1/3&1/2&q/(3q+1)&1/(3q+1)&(q+7)/(12(3q+1))\\
 B&1/2&1/3&2q/(4q+1)&1/(4q+1)&(q+4)/(9(4q+1))
\end{array}
\]
The discriminant numerators $q^2-12q-4$ and $4(q^2-4q-1)$ are positive.
Both rows have $ab=1/6$, $a+b=5/6$, $bU/(1-V)=1/6$ and
$Z=1+H<2$. Substitution gives
\[
 R_{12}=\frac{6q}{7q+1},\quad R_{13}=\frac{42q}{5(7q+1)},\quad
 H_A-H_B=\frac{5(7q+1)}{36(3q+1)(4q+1)}>0.
\]
The example takes $q=17$. As $q$ varies the two rows continue to match
each other, though the readings vary.

\subsection{An interval at fixed readings}\label{sec:interval}
Now fix just one of those pairs, keeping its readings at $q=17$ and $Z=1$. For either choice there is a whole interval of compatible deficits.

Begin before normalization. Give the observed pair conductances $1/3,1/2$, and call the remaining three $b,c,d$. For the diagonal, put $b$ on the label between its endpoints on the shorter arc. The other two have sum $U$ and product $V$. Set
\[
 \ell=\frac{1-b}{1+b},\qquad C=b\ell,\qquad U=\ell(1-V).
\]
To see why this choice helps, use $w=1/6$ and $s=5/6$ on the observed pair. Then $M=bU+V$, $L=b+U$, $N=bV$. The equation $Z=1+H$ is equivalent to $L+M-N=1$, which is exactly the imposed equation for $U$. Thus
\[
 H=\frac{bU+V+5bV}{6},\qquad F=1\quad\text{whenever }0<H<1.
\]
Choose $\sigma=1$ for the side and $-1$ for the diagonal. Then $B_e=V+\sigma bU$. Setting $W=V/(1-V)$ yields
\[
 R_e=\frac{1-B_e}{1-H}
     =\frac{6(1-\sigma C)}{6-C+5(1-b)W}.
\]

Choose $\rho=17/20$ on the side and $\rho=119/100$ on the diagonal. Near $b=1/2$ use
\[
 W=\frac{6(1-\sigma C)/\rho-(6-C)}{5(1-b)},\qquad
 V=\frac{W}{1+W},\qquad U=\frac{\ell}{1+W}.
\]
For either sign, at $b=1/2$ we have $V=1/52$, $U=17/52$, and $H=1/26$. The roots $c,d$ of $z^2-Uz+V$ are $1/4,1/13$. Positivity, distinctness of the two roots and $0<H<1$ persist on a neighborhood. In this neighborhood $R_e=\rho$ and $v_e/F=1/6$, so $T_e=\rho/6$ and $Q_e=\rho^2/6$ stay fixed.

Meanwhile $H$ is a nonconstant rational function of $b$. Indeed, substitution at $b=1/3$ gives $V=1/69$, $U=34/69$ and $H=7/207$ in both cases. A rational function constant on any open interval would be identically constant. Equivalently, differentiating the displayed expressions gives
\[
 H'(1/2)=55/338\quad\text{on the side},\qquad
 H'(1/2)=-295/2366\quad\text{on the diagonal}.
\]
\highlight{Normalize each vector by $1/\sqrt{1+H}$. Now $Z=1$ throughout, both probabilities remain fixed, and $D=\log(1+H)$ varies over an interval.}
The two choices of sign give separate paths. This completes the argument for Proposition~\ref{prop:one}.

\section{Which two pairs suffice?}\label{sec:two}
\begin{theorem}[Two-pair classification]\label{thm:two}
For five positive conductances, the scalar $Z$ and the probabilities $T,Q$
on each of two distinct pairs determine $D$ for every input if and only
if the pairs are disjoint and their chords do not cross.
\end{theorem}

\newcommand{\chords}[5]{%
\begin{tikzpicture}[scale=.30,baseline=-2.4pt]
 \path[use as bounding box] (-1.09,-1.15) rectangle (1.09,1.32);
 \foreach \j in {1,...,5}{\coordinate (v\j) at ({90-72*(\j-1)}:1);}
 \draw[slate!55,thin] (v1)--(v2)--(v3)--(v4)--(v5)--cycle;
 \draw[#5,line width=1.25pt] (v#1)--(v#2) (v#3)--(v#4);
 \foreach \j in {1,...,5}{\fill[ink] (v\j) circle (1.15pt);}
\end{tikzpicture}}
\begin{table}[htbp]
\centering
\caption{The seven dihedral orbits. Label 1 is at the top and the labels
increase clockwise. Counts refer to unordered choices of pairs.}\label{tab:orbits}
\smallskip
\begin{tabular}{@{}lclrl@{}}
\toprule
& Pairs & Position & Count & Conclusion\\
\midrule
\chords{1}{2}{3}{4}{sea} & $12,34$ & Disjoint sides & 5 & Recover, \S\ref{sec:noncross}\\
\chords{1}{2}{3}{5}{sea} & $12,35$ & Disjoint side and diagonal & 5 & Recover, \S\ref{sec:noncross}\\
\chords{1}{3}{2}{4}{rust} & $13,24$ & Crossing diagonals & 5 & Ambiguous, \S\ref{sec:cross}\\
\midrule
\chords{1}{2}{1}{5}{rust} & $12,15$ & Incident sides & 5 & Ambiguous, \S\ref{sec:repeat}\\
\chords{1}{2}{1}{3}{rust} & $12,13$ & Incident, side on short arc & 10 & Ambiguous, \S\ref{sec:example}\\
\chords{1}{2}{1}{4}{rust} & $12,14$ & Incident, side on long arc & 10 & Ambiguous, \S\ref{sec:long}\\
\chords{1}{3}{1}{4}{rust} & $13,14$ & Incident diagonals & 5 & Ambiguous, \S\ref{sec:diag}\\
\bottomrule
\end{tabular}
\end{table}

For disjoint pairs, fix the unused label and match the other four.
For incident pairs, fix the common label and identify reflected choices.
This gives the $\binom{10}{2}=45$ choices of Table~\ref{tab:orbits}.
The crossing signs in Lemma~\ref{lem:plane} are invariant under these symmetries.

\parthead{Choice of scale}
Divide all conductances by $\sqrt F$, writing the scaled entries as $x_i$.
Hereafter $H$ and $B_e$ use these scaled entries, so $F=1$ and
\[
 e_2(x)=1+H,\qquad 0<H=e_4(x)<1,\qquad \delta=1-H,\qquad
 u_e=x_i x_j,\quad R_e=(1-B_e)/\delta .
\]
The deficit is $\log(1+H)$. Each example can be rescaled to any
prescribed $Z$ by multiplication by $\sqrt{Z/(1+H)}$.

For positive $x$ the normalization is equivalent to
$\sum_i\arctan x_i=\pi/2$. Indeed
$\operatorname{Re}\prod_i(s+{\rm i}x_i)=s(s^4-e_2(x)s^2+e_4(x))$.
As $s$ decreases from infinity the sum of the arguments increases strictly
from zero, reaching $\pi/2$ at the largest positive root. This root is
$\sqrt F$. In particular every pair product in this scale is less than one.

\subsection{The reconstruction identity}\label{sec:noncross}
Write the two pairs as $(a,b)$ and $(c,d)$ in normalized conductances, with remaining label $w$. Put $u=ab$, $v=cd$. A side has sign $+1$, a diagonal sign $-1$. Denote the signs by $\eps_1,\eps_2$. A diagonal here separates the unused label from the other pair, so
\[
 B_1=v+\eps_1w(c+d),\qquad B_2=u+\eps_2w(a+b).
\]
Substitute these into $H=uv+uw(c+d)+vw(a+b)$. This gives the reconstruction
\highlight{$\displaystyle
 \delta=\frac{1-uv-\eps_1u(1-v)-\eps_2v(1-u)}
 {1-\eps_1uR_1-\eps_2vR_2},\qquad D=\log(2-\delta).$}
The numerator is at least $(1-u)(1-v)>0$ by the angle condition. The identity and $\delta>0$ guarantee a positive denominator for all realizable data.
The recovered score in the original scale is $Z/(2-\delta)$.

\subsection{Crossing diagonals}\label{sec:cross}
Use the normalized row $(a,b,b,a,w)$, with $u=ab=1/16$, $s=a+b$ and
\[
 a=u/b,\qquad w=\frac{(1-u)^2-s^2}{2s(1-u)}.
\]
For $1/4\le b\le5/6$ we have $s<1-u$. The angle of $a,b$ together has tangent $s/(1-u)$, so the angle sum of the five entries is $\pi/2$. Directly
\[
 H=u^2+2usw,\qquad R_{13}=R_{24}=\frac{1+u+w(b-a)}{1-H}.
\]
At $b=1/4,1/2,5/6$ the common $R$ takes the respective values
\[
 255/229,\qquad 234/185,\qquad 25579882/23367529 .
\]
The first and a root of $R=255/229$ in $(1/2,5/6)$ give identical data. Their $H$ values differ since $s$ increases and $sw$ decreases strictly for $b>1/4$.

\subsection{Moving a repeated entry}\label{sec:repeat}
Use the rows of Section~\ref{sec:example} before rescaling. In
$(a,b,b,c,d)$ the readings on $12,13$ already agree across rows.
In $(a,b,c,d,b)$ the sides $12,15$ have the same signed complement
$cd+b(c+d)$. Both readings therefore agree across rows on both sides,
with $u=1/6$ and $R=17/20$. The permutation preserves $H$ and hence
the difference of deficits.

\subsection{Incident diagonals}\label{sec:diag}
For the last two orbits put $u=1/16$. A sign change will specify an
algebraic example. Any root in each stated interval works.

Use $(a,b,c,c,b)$ with $a=u/c$ and $1/16\le c\le9/10$. Set
\[
 g=\frac{a+2c-uc}{1-2u-c^2},\qquad b=\sqrt{1+g^2}-g.
\]
The denominator is positive, so $\arctan a+2\arctan c<\pi/2$ with tangent $g$. The equation $1-b^2=2bg$ fills the complementary angle. Both observed products equal $u$, and
\[
 H=(2u+c^2)b^2+2ucb,\qquad R_{13}=R_{14}=\frac{1+b^2}{1-H}.
\]
Take one solution of $R=6/5$ on each side of $c=1/4$. The following strict rational brackets follow by substitution and squaring positive quantities.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
$c$ & $1/16$ & $1/4$ & $9/10$\\
$R$ & $(1.13,1.14)$ & $(1.26,1.27)$ & $(1.00,1.01)$\\
\bottomrule
\end{tabular}
\end{center}
Equal $H$ at the two solutions would force equal $b$ from $R$. But at fixed positive $b$ the displayed $H$ increases strictly with $c$.

\subsection{A side on the longer arc of a diagonal}\label{sec:long}
Use $(a,b,c,b,d)$ and set $k=1/16$. For $1\le y\le43/25$ put
\[
 m=\frac{(1-u)(1-k)y}{y^2+k},\quad b=\frac{m+\sqrt{m^2-4u}}2,\quad
 a=u/b,\quad c=\frac{y-b}{1+by},\quad d=k/y .
\]
Here $1/2<m<1$ by monotonicity, so $0<b<y$. The tangents for the groups $(a,b)$, $(c,b)$ and $d$ are $(1-k)y/(y^2+k),y,k/y$. The latter two angles sum to less than $\pi/2$ and have sum tangent $(y^2+k)/[(1-k)y]$. Thus the total angle is correct.

Let $x=bc$. The signed sums for the observations are $x\pm d(b+c)=x\pm k(1-x)$, in that order. Expanding $H=ux+d[u(b+c)+x(a+b)]$ gives
\[
 f(y)=\frac{x}{1-x}\frac{y^2+k^2}{y^2+k},\quad
 \frac{\delta}{1-x}=1-uk+(1-u)f(y),\qquad
 R_{12,14}=\frac{1\mp k}{1-uk+(1-u)f(y)}.
\]
At $y=1,8/5,43/25$ respectively, $f$ lies in $(.11,.12),(.38,.39),(.34,.35)$ by direct substitution. Choose one root of $f=3/8$ in each intervening interval. Both products are $u$ and both $R$ readings agree between the rows. The factor $(y^2+k^2)/(y^2+k)$ is strictly increasing, so their $x$ and hence their $\delta$ differ. This completes the seven cases of Theorem~\ref{thm:two}.

\section{Scope and verification}\label{sec:checks}
At four labels each pair has a unique complement. At five labels the
two successful configurations let the two complement sums eliminate
the unknown scale. The crossing and incident examples show exactly
where that elimination can fail. These are exact identifiability results.
Conditioning near coincident conductances and recovery with noisy readings
remain separate questions.

The accompanying scripts use exact arithmetic.
\texttt{four\_check.py} verifies the endpoint frames, the probability laws
and the one-pair identity. \texttt{inverse\_check.py} checks the marked
coefficients and the quartic ambiguity. \texttt{single\_pair\_check.py}
checks the simultaneous example and the fixed-reading variations.
\texttt{two\_pair\_check.py} compares the seven drawings with all 45 pair choices, checks the reconstruction
identities and supplies algebraic checks for the negative cases.
The proof uses the displayed identities and sign changes, independently
of the scripts.

\processnote

\end{document}

%% file: style.tex
\pdftrailerid{}
\usepackage[letterpaper,hmargin=1.03in,top=1.02in,bottom=1.03in,headheight=15pt,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,tikz,fancyhdr,titlesec}
\usepackage[font=small,labelfont=bf,format=plain]{caption}
\usepackage{enumitem}
\definecolor{ink}{HTML}{192F42}
\definecolor{sea}{HTML}{006960}
\definecolor{rust}{HTML}{A74024}
\definecolor{mist}{HTML}{EAF4F2}
\definecolor{slate}{HTML}{455C71}
\usepackage[pdfencoding=auto,psdextra,colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea]{hyperref}
\hypersetup{pdfauthor={Adam Guetz},pdftitle={\papertitle},
  pdfsubject={Weighted Pluecker participation on the positive Grassmannian}}
\titleformat{\section}{\color{ink}\Large\sffamily\bfseries}{\textcolor{sea}{\thesection}}{0.65em}{}
\titleformat{\subsection}{\color{sea}\large\sffamily\bfseries}{\thesubsection}{0.65em}{}
\titleformat{\subsubsection}{\color{ink}\normalsize\sffamily\bfseries}{\thesubsubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{2.1ex plus 1ex minus .2ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .7ex minus .2ex}{.68ex}
\titlespacing*{\subsubsection}{0pt}{1.3ex plus .65ex minus .2ex}{.45ex}
\setlist{leftmargin=*,itemsep=.35ex,topsep=.5ex}
\newtheoremstyle{statement}{7pt}{6pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\eps}{\varepsilon}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\DeclareMathOperator{\Gr}{Gr}
\newcommand{\highlight}[1]{\par\smallskip\begingroup\noindent\setlength{\fboxsep}{7pt}\colorbox{mist}{\parbox{\dimexpr\linewidth-14pt\relax}{\centering #1}}\par\endgroup\smallskip}
\newcommand{\parthead}[1]{\subsubsection*{#1}}
\newcommand{\paperbegin}{%
  \title{\vspace{-2.5em}\sffamily\bfseries\color{ink}\printedtitle}
  \author{Adam Guetz\thanks{Learned Response Labs. ORCID
   \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}.
   Correspondence to \href{mailto:learnedresponselabs@gmail.com}{\texttt{learnedresponselabs@gmail.com}}.
   See ``A note on process'' for authorship and review status.}}
  \date{December 22, 2026}
  \maketitle\vspace{-1.15em}}
\newcommand{\processnote}{%
\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems.
The proofs, text, software and other artifacts of this program were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code)
operating adversarially: results were reviewed in multi-model audits, each system
checking work produced by the other. The author designed and directed the research
program. The accompanying computations have the specific roles described in the text.

The decision to circulate this paper, and the judgment that the process behind it
makes the results worth a referee's time, are the author's. The results are
offered as proof candidates pending external review. No priority claim is made.

\medskip\noindent{\small\textcopyright\ 2026 Adam Guetz. Text and original figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The accompanying software is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.}}